\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{xcolor,microtype,fancyhdr}
\definecolor{ink}{HTML}{183B51}
\definecolor{accent}{HTML}{006964}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Daily WAPE with unpaired sales and totals: Regret for one series and evidence from a retail panel},
  pdfauthor={Przemys\l aw Lepiarz}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\reg}{\mathcal R}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\linespread{1.075}\selectfont
\thispagestyle{plain}
\noindent{\color{ink}\huge\bfseries Daily WAPE with unpaired\\[2pt]sales and totals\par}
\vspace{6pt}
\noindent{\Large\color{accent}Regret for one series and evidence from a retail panel\par}
\vspace{15pt}
\noindent\textbf{Przemys\l aw Lepiarz}\quad Futuriti Research\\[2pt]
{\small\href{mailto:research@futuriti.pl}{research@futuriti.pl}
\quad\href{https://orcid.org/0009-0005-2458-2994}{ORCID 0009-0005-2458-2994}\\[2pt]
\href{https://github.com/Futuriti/research/tree/main/studies/FR-0002-daily-wape}{FR-0002}\quad
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\quad
\doi{10.5281/zenodo.25429509}}
\par\vspace{8pt}
\noindent{\color{accent}\rule{\linewidth}{0.8pt}}
\par\smallskip
\noindent\textbf{Abstract.}
When weighted absolute percentage error (WAPE) is averaged over days,
a unit of error costs more on a low-volume day. How much does a constant
forecast lose if an auditor knows the sales and totals for the same dates
but cannot pair them? For one series, two feasible assignments determine
the worst-case regret at every decision. We give a finite exchange proof
and a sorting-time minimax rule. When all assignments are feasible,
the rule interpolates between sales ranks and can coincide with the
midpoint of the median interval. On FreshRetailNet-50K, the ordinary
lower median is suboptimal in 26.5\% of eligible series, yet its
in-sample cost is only 0.13 percentage points. Minimizing each series'
worst-case regret raises the observed cost to 0.28 points. Separate worst
cases need not be jointly attainable. In exploratory forward tests,
differences between minimax and the ordinary midpoint were small and
changed sign with the choice of history. Synthetic totals matched or
improved on the observed totals, so we find no clear predictive benefit
from the actual list. The score excludes records with stockouts.


\section{A change of denominator}
Suppose a product sells one unit on a day with ten units of total sales,
and three units on each of two days with one hundred units of total sales.
A constant forecast of three minimizes total absolute error. A forecast of
one minimizes the sum of the three daily error ratios. The first day alone
carries five times the combined weight of the last two.

Choosing three costs $100(2/10-4/100)/3\approx5.33$ percentage points
of mean daily WAPE, holding other forecasts fixed. If the low-volume day
instead had three sales, choosing three would cost nothing relative to
the optimum. What can we infer if we lose the dates?

\par\medskip\noindent{\color{accent}\rule{\linewidth}{0.5pt}}
\par\smallskip
{\small\noindent\textbf{AI assistance and responsibility.}
OpenAI Codex developed the mathematical arguments, searched the literature,
wrote and ran the experiments and verification checks, and drafted the
manuscript. The named author is responsible for the arguments, results,
references and final text. The computational checks described in
Appendix~\ref{sec:rep} were AI-assisted.\par}

\newpage
\subsection*{What is observable?}
Consider a stylized audit of a constant sales forecast used for
replenishment. The retailer can compute the exact loss from its dated
panel. An external auditor has no access to that panel.
For one store--product pair the retailer filters to the days on which the item was
available for the whole scoring period. It exports two separately sorted
lists for those \emph{same days}. One contains that item's sales. The other
contains the chain's total sales across all eligible items on each selected
day. The auditor receives neither dates nor a common row key.
The bound assumes that the retailer supplies two accurate, complete
lists for exactly the same eligible days.

The auditor can independently bound the loss of using the ordinary
median and check whether a reported cost exceeds that bound. A value
within the bound does not certify the retailer's claim. If only a minimum and maximum total may be
released, a looser calculation is possible. A list of totals for the whole
quarter, without the eligibility filter, would not suffice for the
two-list calculation. Separate lists are an assumption about data access,
not a guarantee of anonymity.

FreshRetailNet-50K has dates. We deliberately suppress the link and then
restore it to measure the cost of this precaution. This is a retrospective
sensitivity analysis. For a future week neither list is available. We
therefore test the historical decision rules on subsequent weeks
separately, without presuming that future totals equal past totals.

\subsection*{Relation to previous work}
The weighted-median argument follows Gneiting \cite{gneiting}. In the
special case of positive sales and a denominator equal to the outcome,
the MAPE optimum is the $(-1)$-median discussed by Kolassa \cite{kolassa}.
Here the denominator includes other series and depends on eligibility.

With only interval information, place a vertex at each distinct sale $y$
on a path with ordinary distance. Its uncertain weight is the probability
of $y$ times an interval of reciprocal totals. This is a special case of
additive minmax regret median location \cite{ab}. Linear-time algorithms
already exist for trees \cite{tree}. Theorem~\ref{th:interval} records the
fixed-decision formula and a stability test in the notation of daily WAPE.

Our focus is the restriction to two fixed empirical lists. The gain $\delta_v(y)/d$ defined below is submodular for $v\ge m$
and supermodular for $v<m$. The directional and comonotone couplings
\cite{arnold,nutz} therefore give the two orders in Theorem~\ref{th:match}. Regret under partial information also arises in
the newsvendor problem \cite{perakis}. Guo et al.\ \cite[Prop.~3, Eq.~(45)
and Appendix~E]{guo} use monotone profit differences to reduce worst-case
regret to two endpoint distributions and balance their regrets. In their
model, mass in each demand interval can move to an endpoint independently.

Here each sale must fit a distinct total, so moving one may displace
another. We specialize these ideas to daily WAPE by constructing the
two feasible matchings via exchanges. We then derive a formula in terms
of gaps between ordered sales. This gives a sufficient condition for the ordinary midpoint to be minimax and motivates a test with artificial totals.

\newpage
\section{A focal series and its daily weight}\label{sec:bounds}
Index series by $i$ and dates by $t$. Write $A_{it}=1$ if a row is scored
and zero otherwise, $Y_{it}\geq0$ for sales, and $f_{it}$ for a forecast.
Throughout, $D_t=\sum_i A_{it}Y_{it}>0$. The mean daily weighted absolute
percentage error (WAPE), expressed as a percentage over $H$ dates, is
\begin{equation}\label{eq:wape}
 \frac{100}{H}\sum_{t=1}^H\frac{\sum_i A_{it}|f_{it}-Y_{it}|}{D_t}.
\end{equation}
Pooling numerators and denominators before division weights days in
proportion to $D_t$. Equation~\eqref{eq:wape} weights days equally.

Fix a series and draw a uniform date. Assume $\Prob(A=1)>0$ and condition on $A=1$. One may further
condition on information available at forecast time. Denote the resulting
joint law of sales and total by $P$, and assume $Y$ has nonempty finite
support $S$. For a constant decision $x$ in this stratum define
\[
 R_P(x)=\E_P\frac{|x-Y|}{D},\qquad
 \reg_P(m)=R_P(m)-\min_x R_P(x).
\]
The series contributes $100\Prob(A=1)R_P(x)$ to the expected score when
conditioning only on availability. Both decisions in the regret use the
same law. We assume that the forecast does not change the scored rows.

Put $W=1/D$ and assume $0<\E_P W<\infty$. The probability measure $Q(B)=\E_P[W\ind_{\{Y\in B\}}]/\E_P W$
turns $R_P(x)$ into $\E_P W$ times the ordinary absolute loss under $Q$.
The left and right slopes of the latter loss are $2Q(Y<x)-1$ and
$1-2Q(Y>x)$. Thus its minimizers are the medians of $Q$, and at least one
minimizer belongs to $S$. This is the absolute-loss instance of the
weighted-score principle in \cite{gneiting}.

\subsection*{Only an interval for the total is known}
Fix the marginal law of $Y$, and let $\mathcal P$ contain all joint laws
with that marginal and $\max(L,Y)\le D\le U$, where $0<L\le U$ and
$S\subseteq[0,U]$. Set $a=1/U$ and $b(y)=1/\max(L,y)$. For a fixed $m$
and competitor $v$, define $\delta_v(y)=|m-y|-|v-y|$ and
$z^+=\max(z,0)$, $z^-=\max(-z,0)$.

\begin{theorem}[Exact regret under interval information]\label{th:interval}
For any reference decision $m$,
\begin{equation}\label{eq:box}
 \sup_{P\in\mathcal P}\reg_P(m)
 =\max_{v\in S}\E\big[b(Y)\delta_v(Y)^+-a\delta_v(Y)^-\big].
\end{equation}
The decision $m$ is optimal for every such law precisely when both strict
tails $B=\{Y<m\}$ and $B=\{Y>m\}$ satisfy
\begin{equation}\label{eq:test}
 \E[b(Y)\ind_B]\le a\Prob(B^c).
\end{equation}
\end{theorem}

\newpage
\begin{proof}
A weighted median can be chosen in $S$, so $\reg_P(m)$ is the maximum of
$\E_P[W\delta_v(Y)]$ over $v\in S$. The supremum over $P$ commutes with
this finite maximum. For each fixed $v$, the conditional mean of $W$
given $Y=y$ belongs to $[a,b(y)]$. The objective is linear in that mean.
Choose $D=\max(L,Y)$ where $\delta_v(Y)>0$ and $D=U$ elsewhere. This
attains the corresponding term of~\eqref{eq:box}. Choosing a maximizing
$v$ proves the equality and attainment.

The median condition says that neither strict tail has more weight than
its complement. For either tail, the largest possible difference is
$\E[b(Y)\ind_B]-a\Prob(B^c)$, attained by assigning the upper weight
on $B$ and the lower weight elsewhere. Testing the two tails separately
therefore gives~\eqref{eq:test}.
\end{proof}

When $Y\le L$ almost surely, the test reduces to
$\max\{\Prob(Y<m),\Prob(Y>m)\}\le L/(L+U)$. An atom at $m$ can protect
the decision from a substantial change of weights. A median in a gap
between two equally probable groups loses that protection as soon as $U>L$.

\begin{corollary}[Sharp displacement bound]\label{cor:sharp}
Let $m$ be any ordinary median of $Y$ and $q$ any median under $Q$. Then
\begin{equation}\label{eq:sharp}
 0\le \frac{\reg_P(m)}{\E_P W}
 \le \frac{U-L}{U+L}|m-q|.
\end{equation}
The coefficient cannot be decreased uniformly over $\mathcal P$ and the
admissible marginal laws.
\end{corollary}
\begin{proof}
For $q>m$ put $B=\{Y>m\}$ and $h=q-m$. On $B^c$ one has
$\delta_q=-h$, and on $B$ the triangle inequality gives $\delta_q\le h$.
As $\Prob(B)\le1/2$,
\[
 Q(B)\le
 \frac{\Prob(B)/L}{\Prob(B)/L+\Prob(B^c)/U}\le\frac{U}{U+L}.
\]
It follows that $\E_Q\delta_q\le h(2Q(B)-1)$, as required. For $q<m$
use $B=\{Y<m\}$ and $h=m-q$. Equality is immediate if $q=m$.

For $U>L$, give $(Y,D)=(0,U)$ and $(L,L)$ equal probability.
Then $m=0$ is an ordinary median and $q=L$ is the unique weighted
median. Direct substitution gives equality. Increasing the probability
of $(0,U)$ slightly makes $m$ unique while the ratio approaches the
same bound. For $U=L$ the weights are constant.
\end{proof}

\noindent\textbf{Scope of sharpness.}
The construction describes one focal series. A second series can supply
the nonnegative balance $D-Y$. If all series' marginals are fixed, their
extremal assignments need not coexist. The next section gives a tighter
calculation when the focal series' list of totals is also fixed.

\newpage
\section{Keeping the observed totals}\label{sec:matching}
For $n\ge1$, suppose the scored sales $y_1,\dots,y_n$ and the positive daily totals
$d_1\le\cdots\le d_n$ are known as multisets. A feasible permutation
$\pi$ pairs $y_{\pi(j)}\le d_j$ with each $d_j$. Assume at least one such
permutation exists. Equivalently, the $j$th smallest sale is at most
$d_j$ for every $j$, since the first $j$ totals need $j$ such sales and
sorted order then works. Give each pair mass $1/n$ under $P_\pi$.

\begin{theorem}[Two assignments suffice]\label{th:match}
Visit the totals in increasing order. For $\pi_+$, assign to each $d_j$
the largest unused sale no greater than $d_j$. For $\pi_-$, assign the
smallest eligible unused sale. Both permutations are feasible, and
simultaneously for all $m\in\mathbb R$,
\begin{equation}\label{eq:matching}
 \max_{\pi\ \mathrm{feasible}}\reg_{P_\pi}(m)
 =\max\{\reg_{P_{\pi_-}}(m),\reg_{P_{\pi_+}}(m)\}.
\end{equation}
The two assignments, and their regrets at any one decision, can be
computed in $O(n\log(n+1))$ time and $O(n)$ working memory.
\end{theorem}
\begin{proof}
Fix a reference $m$ and a competitor $v$. Write
$g_i=|m-y_i|-|v-y_i|$. If $v\ge m$, the gain as a function of $y$
is constant to the left of $m$, increases with slope two between $m$
and $v$, and is constant to the right of $v$. For $v<m$ it is
nonincreasing. Thus the largest eligible gain is achieved by choosing
the largest eligible sale in the first case and the smallest in the
second. This choice is independent of the distance from $m$ to $v$.

Take a feasible assignment maximizing $\sum_j g_{\pi(j)}/d_j$ and
agreeing with the specified choices before position $j$. Write $k$ for
its observation at $j$, and $i$ for the greedy choice. There is an
eligible unused observation because $k$ is one. If $i$ is at a later
position $\ell$, swap $i$ and $k$. Feasibility follows from $y_i\le d_j$
and $y_k\le d_j\le d_\ell$. The change in the sum is
\[
 (g_i-g_k)(d_j^{-1}-d_\ell^{-1})\ge0.
\]
Induction yields an optimal greedy assignment. Ties between equal sales
are immaterial. Maximizing over $v$ gives at most the right side of
\eqref{eq:matching}, since either greedy assignment can use its own
best competitor. Feasibility gives the reverse inequality.

Sort the sales once. For $\pi_+$, push newly eligible sales onto a
stack in increasing order and pop its top at each total. For $\pi_-$,
take the next sale in sorted order. After sorting, both passes and
the accumulation of reciprocal weights in sales order take linear
time. A scan then finds each weighted median and its loss.
\end{proof}

If $\max_i y_i\le d_1$, the two assignments simply pair the sorted totals
with the sales in opposite and equal order, respectively. This is the
rearrangement inequality \cite{hlp} applied to gains and reciprocal
totals. Without this condition, unrestricted sorting can be infeasible.
For sales $(0,2,4)$, totals $(1,3,5)$, $m=0$ and $v=4$, the gains
$(-4,0,4)$ would assign sale $4$ to total $1$. Only the same-order
assignment is feasible.

\newpage
\subsection*{Choosing a decision before the pairing is known}
Write $r_-$ and $r_+$ for the two regrets on the right of
\eqref{eq:matching}. The permutations in the theorem do not depend on
the reference forecast. This permits optimization of the reference
itself using only two piecewise linear functions. The crossing argument
parallels that of Guo et al.\ \cite[Appendix~E.2]{guo}.

\begin{corollary}[Minimax decision]\label{cor:minimax}
Let $q_-$ and $q_+$ be the lower weighted medians of the two assignments.
Then $q_-\le q_+$. There exists $x^*\in[q_-,q_+]$ satisfying
\[
 r_-(x^*)=r_+(x^*).
\]
Every such point minimizes the maximum regret over feasible assignments.
A minimizing decision and its value can be found in linear time once
the two assignments and sales order are available.
\end{corollary}
\begin{proof}
For each threshold $z$, use the exchange argument with gain
$\ind_{\{y\le z\}}$. The smallest-sale rule maximizes weighted mass
below or at $z$ and the largest-sale rule minimizes it. The two
normalizing sums $\sum_j 1/d_j$ coincide, so the lower medians are
ordered as claimed.

Each regret is a convex, continuous function with minimum zero at its
respective median. On $[q_-,q_+]$, $r_-$ is nondecreasing and $r_+$
is nonincreasing. Their difference is nonpositive at the left endpoint
and nonnegative at the right. At any crossing, moving left cannot
reduce $r_+$ and moving right cannot reduce $r_-$. This argument also
covers coincident medians and a whole interval of crossings.

For the computational claim, initialize the two losses and right slopes
at the smallest sale. At each subsequent distinct sale $y$, each slope increases by twice
the sum of its assigned reciprocal weights at $y$, divided by $n$.
Integrating the constant slopes between consecutive sales gives all
breakpoint values. Subtract the respective minimum losses and locate
a zero of the difference by linear interpolation, taking either end
of a zero segment.
\end{proof}

\paragraph{Example.}
Take sales $(0,0,1)$, totals $(1,1,4)$ and $m=0$. Even when the sale
of one receives weight one, the two zeros receive total weight at least
$1+1/4$. Thus both assignments have the same unique median zero.
With only the bounds $[1,4]$, weights $(1/4,1/4,1)$ are allowed and
the regret of zero can reach $1/6$. Knowing the multiset removes this
possibility because the large denominator occurs only once.

For a case where balancing is necessary, take sales $(0,1)$ and totals
$(1,3)$. On $[0,1]$ the two regrets are $x/3$ and $(1-x)/3$.
The minimax forecast is $1/2$ with regret $1/6$, although neither
assignment has a median at $1/2$. This is a decision against unknown
pairing, distinct from estimating either weighted median.

\paragraph{Returning to the retail example.}
For the two lists $(1,3,3)$ and $(10,100,100)$ in Section~1, the
two regret curves on $[1,3]$ are $0.08(x-1)/3$ and $0.10(3-x)/3$.
They cross at $x=19/9$. An analyst who cannot link dates can therefore
limit the contribution to excess daily WAPE to 2.96 percentage points
(rounded), compared with a worst case of 5.33 points for the ordinary
median of three. If the pairing is known, the appropriate weighted
median achieves zero regret.

\newpage
\subsection*{How the minimax decision interpolates sales ranks}
Suppose every sale fits every total. Write $x_1\le\cdots\le x_n$
for sorted sales, $w_j=1/d_j$ for nonincreasing reciprocal totals and
$W_{\rm tot}=\sum_j w_j$. Define
\[
 c_j=2\sum_{i=1}^{j}w_i-W_{\rm tot},\qquad
 k=\min\{j:c_j\ge0\}.
\]
Thus $x_k$ is the lower median under $\pi_-$ and $x_{n+1-k}$ is the
\emph{upper} median under $\pi_+$. Since the first $\lceil n/2\rceil$ weights
carry at least half the mass,
$k\le\lceil n/2\rceil$.

\begin{proposition}[Interpolation between ranks]\label{prop:rank}
For $x_k\le z\le x_{n+1-k}$, put $h_j=x_{j+1}-x_j$ and
$u_j(z)=\min\{h_j,\max(0,z-x_j)\}$. Then
\begin{align*}
 n r_-(z)&=\sum_{j=k}^{n-k} c_j u_j(z),\\
 n r_+(z)&=\sum_{j=k}^{n-k} c_{n-j}\big(h_j-u_j(z)\big).
\end{align*}
An empty sum is zero. Any crossing in this interval is minimax.
If $k=\lceil n/2\rceil$, the midpoint of the ordinary median interval
is a minimax decision. For even $n$ and nonconstant weights in this
case, the midpoint is the unique minimax decision.
\end{proposition}
\begin{proof}
With nonincreasing weights in sales order, the slope of $n r_-$ on a
nonempty gap $(x_j,x_{j+1})$ is $c_j$. With reversed weights the
corresponding slope of $n r_+$ is $-c_{n-j}$. Integrate the first
from $x_k$ and the second backwards from $x_{n+1-k}$. Both starting
regrets vanish and tied sales give zero-length gaps. The monotonicity
argument in Corollary~\ref{cor:minimax} applies with the upper median
as the right endpoint.

For $n=2s+1$ and $k=s+1$ the endpoints coincide. For $n=2s$ and
$k=s$ only the central gap remains. Both coefficients are $c_s$.
If weights are constant, the whole median interval minimizes both
losses. Otherwise $c_s>0$, since the first $s$ weights sum to more
than the last $s$. Equal regret then requires equal distances to the
endpoints, and moving beyond either side of the midpoint strictly
increases the larger regret by convexity. If the central sales coincide,
both weighted medians are unique there.
\end{proof}

Multiplying all totals by a common factor leaves the crossing unchanged
as long as feasibility stays unrestricted. The rule can therefore
smooth a lower median even with a fabricated weight profile. Shuffling
the same list cannot test the value of its shape. Section~\ref{sec:forward}
uses both an ordinary midpoint and entirely synthetic lists as controls.

\paragraph{How often do the decisions coincide?}
In the training panel described next, the first crossing agreed with
the midpoint to $10^{-9}$ in 5,405 of 49,912 nonempty histories (10.8\%).
After splitting by weekday, agreement rose to 258,251 of 347,391
nonempty strata (74.3\%). The sufficient rank condition held in 471
and 240,843 cases, respectively. Equal aggregate scores need not imply
equal decisions. Even for odd samples, the rule can move away from
the median when more than one gap enters the formula.

\newpage
\section{Sensitivity in 90 days of retail data}\label{sec:panel}
FreshRetailNet-50K \cite{wang,data} records daily sales and hourly stock
status. In the training split, 50,000 store--product series run from
28 March to 25 June 2024. We score an observation when the released
stockout count for hours 06 through 21 is zero. This yields 2,507,994
training observations. The daily scored sales totals range from
9,898.06 to 39,730.41 in dataset units.
The minimum (8 April) includes 13,088 rows and the maximum (2 June) includes 33,017. Write $D_t=N_t\bar Y_t$ for eligible count times mean eligible sale.
The ratio of totals is $4.01$, comprising a count ratio of $2.52$ and
a mean-sale ratio of $1.59$. Counts account for
$\log(33017/13088)/\log(39730.41/9898.06)\approx 67\%$ of this log
difference. This is an accounting identity for two dates. It cannot
separate changes in demand from changes in availability.

For each series with $n_i>0$ scored dates, let $m_i$ denote the sale
at rank $\lceil n_i/2\rceil$ in ascending order. Compute its regret
under the actual pairing, under all permutations of its own list of
totals and under the interval from the smallest to the largest such
total. Every sale is below the smallest total, so the order constraint
never binds at panel level.

\begin{center}
\begin{minipage}{.99\linewidth}
\small
\noindent\textbf{Table 1.} Sensitivity of ordinary lower medians. A series is stable
when its regret is zero for every allowed assignment. The last column
sums the individual regrets with weights $100n_i/90$.
\par\medskip
\centering
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Information retained & Stable & Positive regret possible & Sum (pp)\\
\midrule
Actual pairing & 36,709 & 13,203 & 0.13\\
Multiset of totals & 2,912 & 47,000 & 1.38\\
Range of totals & 153 & 49,759 & 9.58\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

Among 49,912 eligible series, 9,359 have a lower weighted median below
$m_i$ and 3,844 have one above it. The other 88 series in the panel
have no eligible dates. The observed cost compares two constant
decisions on the same training data.

The multiset restriction reduces the sum of separate bounds by 86\%.
Replacing each lower median by the first crossing in
Corollary~\ref{cor:minimax} reduces the multiset bound further, from
1.38 to 0.99 points. On the observed pairing, that precaution raises
regret from 0.13 to 0.28 points.

All three bounds sum individual worst cases. Each regret uses the
optimum for its own pairing. One panel need not attain these sums.
Consider three series with two scored days each, all with sales
multiset $\{0,1\}$, and shared totals $(1,2)$. A feasible panel has sales
$(1,0)$ for one series and $(0,1)$ for the others. Each ordinary lower
median is zero. Its largest individual regret, $1/4$, occurs when the
one is paired with total one. Under the fixed totals, exactly one series
can do this and the others have zero regret. The feasible sum is
$1/4$, whereas either collection of separate maxima sums to $3/4$.
\paragraph{When the constraint matters.}
Recompute totals within each store for the same training period. Omit
the 123 store-days with zero totals among 80,820 store-days, leaving 49,901 series
with a positive total on at least one eligible date. For 922 series in
364 stores the largest sale exceeds the smallest eligible store total.
The reverse pairing is infeasible. Enforcing the constraint strictly
lowers the lower median's worst-case regret in 89 of 49,901 series
($0.18\%$, tolerance $10^{-12}$). Among those 89, the median decrease
in the mean error ratio over eligible days is 0.37 percentage points
(quartiles 0.10 and 1.12). These are series-level changes with store
totals. Table~1 uses chain-wide totals.

\newpage
\section{Do historical totals improve forecasts?}\label{sec:forward}
We forecast seven days at a time for all 50,000 series. The windows
begin on 12, 19 and 26 June 2024. The first two informed model selection.
The third is the public evaluation week. Histories end the day before
each window. We designed these diagnostics after seeing the original
evaluation, so none of the weeks is a fresh test of these hypotheses.

\paragraph{Median controls.}
Use all eligible observations, those matching the target weekday, or
those in the previous 28 calendar days. Within each sample compare the
lower median, midpoint of the median interval, lower median weighted
by the actual $1/D_t$, and minimax decision from the unpaired lists.
Use the first crossing for minimax. For the synthetic controls replace the $n$ totals by a geometric sequence
from $C$ to $2C$ or $4C$, where $C$ exceeds every sale in the batch.
Use $C$ alone for $n=1$. The common scale cancels. Only the sample size
determines each artificial weight profile. For an empty restricted sample
use the corresponding full-history rule. With no eligible history use
the lower median of all prior recorded sales for every rule.

\begin{center}
\begin{minipage}{\linewidth}
\small
\noindent\textbf{Table 2.} Mean daily WAPE (\%) by week start and over
all dates. Differences $\Delta$ in percentage points are relative to the
first row of each block. Negative values favor the indicated method.
Intervals are paired store bootstrap percentiles. Differences use
unrounded scores.
\par\medskip\centering
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrrrrr@{}}
\toprule
History & Rule & 12 Jun & 19 Jun & 26 Jun & Mean & $\Delta$ & 95\% interval\\
\midrule
All & Lower & 39.15 & 39.05 & 38.75 & 38.98 & -- & --\\
 & Midpoint & 39.07 & 38.88 & 38.60 & 38.85 & $-0.13$ & $[-0.15, -0.12]$\\
 & Weighted & 40.17 & 39.91 & 39.72 & 39.93 & $0.95$ & $[0.91, 0.99]$\\
 & Minimax & 39.09 & 38.90 & 38.62 & 38.87 & $-0.11$ & $[-0.13, -0.09]$\\
 & Synthetic 2 & 39.08 & 38.90 & 38.62 & 38.87 & $-0.11$ & $[-0.13, -0.10]$\\
 & Synthetic 4 & 39.04 & 38.85 & 38.58 & 38.83 & $-0.16$ & $[-0.18, -0.13]$\\
\midrule
Weekday & Lower & 40.65 & 41.09 & 40.27 & 40.67 & -- & --\\
 & Midpoint & 40.02 & 40.16 & 39.36 & 39.85 & $-0.82$ & $[-0.87, -0.78]$\\
 & Weighted & 41.70 & 41.49 & 40.80 & 41.33 & $0.66$ & $[0.61, 0.71]$\\
 & Minimax & 39.97 & 40.13 & 39.33 & 39.81 & $-0.86$ & $[-0.91, -0.82]$\\
 & Synthetic 2 & 39.95 & 40.11 & 39.30 & 39.79 & $-0.89$ & $[-0.93, -0.84]$\\
 & Synthetic 4 & 39.68 & 39.94 & 39.13 & 39.58 & $-1.09$ & $[-1.14, -1.04]$\\
\midrule
28 days & Lower & 35.19 & 35.15 & 34.83 & 35.06 & -- & --\\
 & Midpoint & 35.14 & 34.84 & 34.52 & 34.83 & $-0.22$ & $[-0.24, -0.20]$\\
 & Weighted & 35.10 & 34.94 & 34.82 & 34.95 & $-0.11$ & $[-0.13, -0.09]$\\
 & Minimax & 35.13 & 34.84 & 34.50 & 34.82 & $-0.24$ & $[-0.26, -0.22]$\\
 & Synthetic 2 & 35.12 & 34.82 & 34.47 & 34.81 & $-0.25$ & $[-0.27, -0.23]$\\
 & Synthetic 4 & 35.06 & 34.76 & 34.38 & 34.74 & $-0.32$ & $[-0.35, -0.30]$\\
\midrule
Tree & Equal cost & 30.62 & 31.01 & 28.98 & 30.20 & -- & --\\
 & Weighted & 30.54 & 31.05 & 29.03 & 30.21 & $0.004$ & $[-0.009, 0.018]$\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

\noindent\textbf{Paired uncertainty.}
Draw 898 stores with replacement 2,000 times (seed 20261220), keeping
each store's 21 days together. For each draw use the same multiplicities
for every method, recompute daily ratios, then difference their means.
The forecasts stay fixed. These pointwise intervals describe variation
across stores conditional on these dates and fits. They omit dependence
between stores, week and seed variation, and selection uncertainty.

\newpage
\subsection*{Does the observed list add predictive information?}
The choice of history mattered more than the choice of rule. Restricting
the lower median to 28 days cut WAPE from 38.98\% to 35.06\% (3.92 points).
Within each history the spread across the lower median, midpoint, minimax
and synthetic rules was at most 1.09 points.

With all history, the minimax rule improves on the lower median by
0.11 points but loses to the midpoint by 0.02 points (paired 95\%
interval $[0.01,0.03]$). For weekday histories the midpoint alone
recovers 0.82 of the 0.86 points gained over the lower median. Minimax
beats the midpoint by 0.04 points there (paired interval $[-0.04,-0.03]$).

Neither comparison isolates the value of the actual list. A synthetic
twofold range gives almost the same all-history score as the observed
list. The fourfold synthetic range scores better in every block of
median rules, by 0.05, 0.23 and 0.09 points on average, respectively.
The tested geometric profiles can reproduce the aggregate gain without
the observed totals. The mechanism may differ across series. These checks do not select a profile for future use.

\subsection*{Why might historical weighting hurt?}
With all history, weighting raises error by 0.95 points versus the
lower median. Earlier dates receive disproportionate weight. For each
series with eligible observations, compute the mean age of its labels
in days before the origin, first uniformly and then with normalized
inverse totals. Average these ages equally across series. At the final
origin the results are 43.68 and 47.50 days. Across all three origins
weighting shifts the mean back by 3.27 to 3.83 days. This concerns
label weights, not the age of the selected observation.

With only the preceding 28 days, the absolute age shift is below 0.16
days at each origin. The weighted median now beats the lower median
by 0.11 points but still loses to the midpoint by 0.12. The change in
the weighted-minus-lower contrast is $-1.06$ points (paired interval
$[-1.10,-1.01]$). The short window required full-history fallback for
275, 238 and 159 series, respectively.

As a further diagnostic, we independently shuffle the observed reciprocal
totals among eligible dates within each series and origin, preserving
the weights but breaking their link to sales. Average the scores of
32 random weighted-median forecasts (seed 20261221), keeping fallback
forecasts fixed. The resulting WAPE is 38.89\% for all history and
34.90\% for the short window, versus 39.93\% and 34.95\% with the real
pairing. This pattern is consistent with drift. Changing the window
also changes sample size, eligibility and composition. The shuffle
does not identify the cause or represent a coherent alternative panel.

\paragraph{Paired tree fits.}
Both LightGBM fits \cite{ke} in Table~2 use history and calendar flags
with the same training rows, seed, tree budget and target scaling.
One gives absolute errors equal unit cost. The other multiplies that
cost by $\bar D/D_t$, with $D_t$ computed over all eligible series on
the training label date and $\bar D$ the pre-origin daily mean. No
future total enters a predictor. The difference changes sign across
weeks and its store interval includes zero.

\newpage
\section{What changes when future inputs are supplied?}\label{sec:model}
To put the weighting effects in context, we compare them with changes
in the information available to the forecaster. The original three-model
ensemble assumes advance knowledge of calendar flags, promotions,
discounts and weather \cite[Sec.~4.2]{wang}. We take the released values
as supplied. No archived forecast or planning timestamp establishes
that these values were available at the origin.

Training uses eligible labels only. Historical features retain days with
stockouts. Stockout timing can inform demand estimation \cite{jain},
and the value of stockout history depends on label selection \cite{zhang}.
Because eligibility can depend on demand, the score measures performance
conditional on availability. We do not extrapolate it to excluded rows.

\subsection*{A scale based on available hours}
For a series at a given origin, let $s_t$ be its historical stockout
count, $e_t=1-s_t/16$, and $I_k$ the $k$ days immediately before the
origin. Define
\begin{equation}\label{eq:scale}
 z=\frac{1+\sum_{t\in I_{42}}Y_t}{1+\sum_{t\in I_{42}}e_t},
 \qquad
 c=\operatorname{clip}_{[0.12,30]}
 \left(\frac{4z+\sum_{t\in I_{21}}Y_t}{4+\sum_{t\in I_{21}}e_t}\right).
\end{equation}
A tree predicts $Y/c$ and each row has weight $c$. For absolute loss,
$c|Y/c-u|=|Y-cu|$ restores the original unit of error. The reweighted
control in Table~2 alone multiplies $c$ by $\bar D/D_t$. Models B and C
use Fair loss $\rho_\lambda(r)=\lambda^2(|r|/\lambda-\log(1+|r|/\lambda))$
on the scaled residual $r$. This smooth alternative downweights large
residuals relative to squared loss. Its derivative is $r/(1+|r|/\lambda)$.
The resulting fit need not target a median. B uses the default $\lambda=1$,
while C uses 0.16 for a quicker transition toward linear growth. These
are empirical choices, with no optimality claim for daily WAPE.

\subsection*{Direct predictors}
All models use a shared fit across series and horizons. Inputs include
horizon, weekday, holiday flag, numeric product, city and category IDs,
lags, exposure, sales dispersion and historical discounts. Windows span
3, 7, 14, 28 and 42 days. The six previous occurrences of the target
weekday supply aligned history. A, B and C add future weather, promotion
flags and discount ratios rounded to three decimal places. Predictions
are clipped below at zero.

\paragraph{Model A.}
For a future discount ratio $d_*$ and historical ratio $d_t$, use
$k_t=(1+((d_t-d_*)/\tau)^2)^{-1}$ for $\tau=0.015$ and $0.07$.
Features include kernel-weighted sales on fully available days,
kernel-weighted exposure and the difference between local and mean
discounts for the product across stores and within its city.

\newpage
\noindent\textbf{Model B.}
Extend A with a profile of sales by hour. Over fully available days of the past
42 days, let $u_{ih}$ be sales in hour $h$ and $M_i$ total daily sales
summed over those days for series $i$. Use the group ratio
$r_{gh}=\overline u_{gh}/(\overline M_g+0.01)$, with bars denoting
means across series in group $g$. Put $r_h=\sum_i u_{ih}/\sum_i M_i$.
The smoothed profile and exposure are
\[
 p_{ih}=\frac{u_{ih}+20\,r_{\mathrm{product}(i),h}
 r_{\mathrm{store}(i),h}/(r_h+10^{-6})}{M_i+20},
 \qquad
 \widetilde e_{it}=
 \frac{\sum_{h=6}^{21}p_{ih}B_{ith}}{10^{-6}+\sum_{h=6}^{21}p_{ih}},
\]
where $B_{ith}=1$ marks an available hour. The profile supplies additional
rolling features alongside~\eqref{eq:scale}. Store and product statistics
summarize changes in recent sales, holiday sales and discount response.

\paragraph{Model C.}
Extend B with promotion shares, local deviations from mean discount, mean absolute
discount deviations and full-price shares by product, city--product,
store and store--category. These aggregates use the supplied promotional
calendar only. Historical slope features relate scaled sales to discounts
over available days, both globally within a series and locally within
0.04 of the target discount ratio.

\subsection*{Selection on two development weeks}
The original comparison included A, B, C and the equal means BC and
ABC. ABC had the lowest unscaled mean error among these candidates.
Its advantage over BC came from the first week. AB and AC are additional
comparisons computed after review, without changing the model.

\begin{center}\small
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
\textbf{Table 3.} Validation WAPE (\%) & 12--18 June & 19--25 June & Mean\\
\midrule
A & 29.26 & 30.03 & 29.65\\
B & 29.03 & 29.64 & 29.33\\
C & 29.08 & 29.64 & 29.36\\
BC & 28.95 & 29.56 & 29.26\\
ABC & 28.89 & 29.57 & 29.23\\
ABC scaled by 1.02 & 28.94 & 29.14 & 29.04\\
Scaled, selective rounding & 28.88 & 29.08 & 28.98\\
Scaled, all series rounded & 28.84 & 29.05 & 28.94\\
\midrule
AB (post hoc) & 28.95 & 29.65 & 29.30\\
AC (post hoc) & 28.96 & 29.64 & 29.30\\
\bottomrule
\end{tabular*}
\end{center}

\noindent Dropping B from ABC raised mean validation error by 0.07 points
(AC versus ABC). This comparison changes the averaging weights too.
With 8,000 validation series and a smaller common training budget,
the B-style model scored 29.83\% with both hourly and group features,
29.68\% without hours, 29.74\% without groups and 29.65\% without
either. These results give no evidence for a separate benefit from the
hourly profile. B was retained as part of the selected average.

\newpage
\subsection*{Calibration and rounding}
For each original candidate the scale grid was $0.97,1,1.02,1.04,1.06,1.08$.
A correction had to improve mean WAPE by at least 0.05 percentage points
without worsening either week by more than 0.05 points. For ABC the
factor 1.02 passed narrowly. It cost 0.047 points in the first week,
only 0.003 inside the limit. The entire net gain came from a 0.433-point
improvement in the second week. Larger increases failed the first-week
check. We reused both weeks throughout development, so this choice may
be sensitive to the particular dates.

The dataset card \cite{data} describes sales rescaled by an undisclosed
factor. A grid of tenths may be an artifact of that transformation.
We rounded the scaled average to the nearest tenth (ties to even) only
when every earlier sale satisfied
$|10Y_t-\operatorname{round}(10Y_t)|<10^{-4}$. This applied to 25,447
series at the final origin. Rounding all series worked better on both
validation weeks (Table~3). The selective rule limits rounding to series
with observed support on that grid. It has no interpretation in physical
units and makes no assumption that the grid persists.

\subsection*{Removing discount and weather inputs}
In the training split, 0.38\% of discount ratios differed from their three-decimal rounding by more than $10^{-6}$. The share of zero sales was 63.4\% in these rows and 4.5\% overall.
Rounding the future discount ratio removes a direct precision signal.
It cannot rule out a price computed from realized transactions.

We refit A, B and C for each window and each removal, holding training
rows, seed, hyperparameters, averaging, scaling and rounding fixed.
Removing future discounts also removes price interactions and peer
discount summaries. Removing weather drops the four supplied values and
their contrasts with history. All variants retain historical discounts
and the future activity flag, which may itself reveal promotions. Removing
both inputs therefore differs from the calendar control in Table~2.
For each of the nine feature masks, changing the omitted fields on a
sample at the first origin left the retained inputs unchanged.

\begin{center}\small
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
\textbf{Table 4.} Daily WAPE (\%) & 12 Jun & 19 Jun & 26 Jun & Mean\\
\midrule
Full ensemble & 28.88 & 29.08 & 27.06 & 28.34\\
Without future discount & 29.80 & 29.83 & 27.74 & 29.13\\
Without future weather & 28.77 & 29.14 & 26.98 & 28.30\\
Without both & 29.82 & 30.04 & 27.66 & 29.17\\
\bottomrule
\end{tabular*}
\end{center}

\noindent Removing discount raised error in each week, by 0.78 points on average
from unrounded scores. Removing weather alone lowered the mean by
0.04 points, with the sign changing across weeks. Omitting both raised
the mean by 0.83 points. The weather-free fit scored 26.98\% in the
last week. It was examined after the evaluation and does not replace
the original forecast. Omitting both fields still leaves a 1.32-point
gap to the calendar control in that week. The two fits differ in model
design, features and calibration. These comparisons show input sensitivity. They cannot establish whether the discount was known
in advance or whether it contains information about realized sales.

\newpage
\section{Reading the benchmark result}
\paragraph{Two aggregations.}
Wang et al.\ \cite[Sec.~5.1]{wang} write WAPE and WPE as ratios of
sums in Eqs.~(4)--(5). They also use these metrics for forecasting
but do not specify the across-day aggregation for Table~3. The public
forecasting script \cite{code} averages daily ratios on rows with zero
stockout counts. We follow that convention in~\eqref{eq:wape}.

Of 350,000 forecasts, 206,562 enter the score. Daily WAPE is
\textbf{27.06\% with the supplied discount and 27.74\% without it}.
Pooling all dates gives 27.09\% and 27.79\%, respectively. Replacing
$|f-Y|$ by $f-Y$ gives daily signed WPE of $-1.53\%$ and $-1.34\%$,
indicating net underprediction.

\begin{center}\small
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lrrrrrrr@{}}
\toprule
\textbf{Table 5.} & Jun 26 & Jun 27 & Jun 28 & Jun 29 & Jun 30 & Jul 1 & Jul 2\\
\midrule
Scored rows & 29,914 & 31,430 & 33,810 & 32,625 & 25,190 & 27,304 & 26,289\\
Total $D_t$ & 34,384 & 35,836 & 38,460 & 44,539 & 38,859 & 32,058 & 31,406\\
Full (\%) & 25.96 & 26.53 & 27.36 & 27.80 & 27.44 & 26.79 & 27.53\\
No disc. (\%) & 26.78 & 27.26 & 27.94 & 28.80 & 28.05 & 27.44 & 27.94\\
\bottomrule
\end{tabular*}
\end{center}

\noindent On the same rows, repeating sales from one week earlier gives
38.95\% daily WAPE and averaging the last four matching weekdays gives
36.54\%. Resampling 898 stores with replacement 2,000 times and retaining
each store's whole week gives a 95\% percentile interval of
26.73--27.39\% for the full ensemble. This describes store variation conditional
on one week and one fitted forecast. Common shocks are fixed. The resampling
does not capture dependence across stores or variation across weeks
and training seeds.

\paragraph{Published scores.}
Wang et al.\ \cite[Table~3]{wang} report 29.02\% for a Temporal Fusion
Transformer trained with TimesNet recovery. We did not refit that model,
obtain its row predictions or verify the exact scoring revision and seed
aggregation used in the table. Our locked forecast scores 27.06\%,
1.96 points (6.76\% relative) below that reference. Removing future
discounts gives 27.74\%. This descriptive comparison cannot establish
a paired improvement or an independently verified record.

Azar \cite[Tables~4--5]{azar} reports 32.79\% on all rows and 29.36\% pooled
on rows without stockouts in a recursive pipeline. Chen and Jin
\cite[pp.~336--337]{chen} report 29.27\% pooled across seven rolling
one-day forecasts, updating histories after each completed day. Neither design matches our fixed seven-day origin. The
27.62\% in \cite[Table~2]{wang} concerns reconstruction on simulated masks.

\subsection*{Conclusion}
On this panel many median decisions changed at little cost. Minimax
regret protects against missing historical links. The forward comparisons
do not show that the observed list of totals improves forecasts over
simple interpolation controls. The effect of inverse weighting depends
on the history window. Prospective evaluation needs fresh dates,
timestamped promotion plans and archived weather forecasts. Accuracy on
eligible sales cannot establish accuracy for demand lost to stockouts.

\newpage
\linespread{1.00}\selectfont
\appendix
\section{Replication details}\label{sec:rep}
\paragraph{Data and indexing.}
Use the two Parquet files of Dingdong-Inc's FreshRetailNet-50K
\cite{data}, revision \texttt{c374e85975c82816c495acfa904cc55ab14a47d3}.
Sort by store, product and date. The training dates are indexed $0$
through $89$. The three origins are $a=76,83,90$. A label is eligible
exactly when \texttt{stock\_hour6\_22\_cnt} equals zero. The primary
forecast reads only identifiers, dates, \texttt{holiday\_flag},
\texttt{activity\_flag}, \texttt{discount}, \texttt{precpt},
\texttt{avg\_temperature}, \texttt{avg\_humidity} and
\texttt{avg\_wind\_level} from the forecast horizon. Future sales and
availability enter scoring only.

\paragraph{Training rows.}
For each fit, initialize NumPy's default generator with seed 321. Visit
origins $b=a-7,a-7-s,\ldots$ while $b\ge42$, with stride $s$ as below.
At each $b$ draw one independent uniform $h\in\{0,\ldots,6\}$ per
series in sorted order. Keep rows eligible at $b+h$. Evaluate historical
features strictly before $b$. At prediction time evaluate all seven
horizons without updating history.

\begin{center}\small
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}lrrrrl@{}}
\toprule
\textbf{Table 6.} Fit & Features & Stride & Trees & Rate & Objective\\
\midrule
Calendar (both) & 59 & 3 & 125 & 0.075 & Absolute\\
A & 92 & 3 & 125 & 0.075 & Absolute\\
B & 125 & 5 & 90 & 0.075 & Fair, $\lambda=1$\\
C & 156 & 5 & 120 & 0.085 & Fair, $\lambda=0.16$\\
\bottomrule
\end{tabular*}
\end{center}

Table~6 uses a maximum of 31 leaves, a minimum leaf-size parameter of 120, 95 bins,
feature fraction 0.83, seed 321 and column-wise training. The 8,000-series
ablation uses seed 216, every third retained training row at stride five,
60 trees, 23 leaves, 63 bins, minimum leaf size 90 and rate 0.09.
All four diagnostic fits use the same sampled rows.

\paragraph{Data and numerical checks.}
Dingdong-Inc released the data under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
We reordered, filtered and aggregated records and constructed features.
Training sales were converted to single precision, then accumulated in
double precision for the sensitivity calculations. For each $n=1,\ldots,4$, enumerate sorted sales
from $\{0,1,2,4\}$ and totals from $\{1,2,3,5\}$, allowing repeats.
For 1,037 feasible list pairs, including 478 with infeasible reverse
order, exact rational enumeration checked Theorem~\ref{th:match} at
all sales, $-1,1.5,5$ and the crossing. At the crossing, select all maximizing permutations. Their smallest
left slope and largest right slope bracketed zero. In unrestricted cases we also checked
Proposition~\ref{prop:rank} at sales and gap midpoints in its domain
and at the crossing. Table~1 uses a regret tolerance of $10^{-14}$.

\paragraph{Reproducibility.}
We used Python 3.14.3, NumPy 2.5.3, SciPy 1.18.1, LightGBM 4.7.0 and
DuckDB 2.0.1. For the original evaluation we saved local hashes of the
plan, code and forecasts before scoring. They provide no external
timestamp. A separate SQL join by store, product and date agreed to
eight decimals in percentage units. Rebuilding the four original forecast
arrays in a fresh environment on the same host reproduced them byte
for byte. This check excludes selection and the later diagnostics.
The single-week store bootstrap used seed 20261219.
The \href{https://github.com/Futuriti/research/tree/main/studies/FR-0002-daily-wape}{FR-0002 repository}
provides the code, input checksums, comparison table and reference results.

\end{document}